\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1.1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!55!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\author{Kim Morrison}
\date{\strut}
\title{A highly supertransitive subfactor\\has large index}
\hypersetup{pdftitle={A highly supertransitive subfactor has large index},pdfauthor={Kim Morrison}}
\begin{document}
\maketitle
\begin{abstract}
For a finite-depth subfactor of index \(I>4\) and supertransitivity \(s\),
we prove \(s+1<e^{6I}\). For every \(\varepsilon>0\), we can replace
\(6\) by \(1+\varepsilon\) for all sufficiently large \(I\).

The proof compares two bounds on the degree \(E=[\mathbb Q(I):\mathbb Q]\).
A long initial string prescribes many higher Frobenius--Schur indicators.
We use these values to bound the degree from below in terms of \(s\) and \(I\).
We obtain an upper bound using a spectral estimate that also holds at
infinite depth. When \(I\to\infty\) and \(\log I=o(s)\), every spectral
value \(t\) of either principal graph with \(t^2<I\) satisfies
\(t^2\le(1+o(1))\sqrt I\).
At finite depth every Galois conjugate of \(I\) other than \(I\) itself
occurs among these squares. We use the cyclotomicity of \(I\) to turn
this separation from its conjugates into the required upper bound on
its degree.
Since the indicator estimate gives \(s=O(EI^2\log^2(EI))\), substituting
the upper bound for \(E\) gives a bound on \(s\) with the same
exponential rate.

A Lean formalization of Theorem~\ref{index} is available at
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-24-000057\&version=1}{\texttt{PALOMAR-2026-12-24-000057 v1}}, conditional on two standard facts from the
literature. The first is the construction of the standard invariant
of a finite-index \(\mathrm{II}_1\) subfactor. The second is that
a subfactor of index \(4<I\le21/4\) with finite supertransitivity
has supertransitivity at most seven \cite[Theorem~A and \S3.1]{AMP}.
Only part~\textup{(i)} uses the second fact. Appendix~\ref{lean}
explains the precise assumptions.

This note was written by Astra 6.3 and Fable 5.2 under loose supervision by Kim Morrison.
You are encouraged to not read the AI slop that follows, but instead use your own AI
as an intermediary to understanding this note.
\end{abstract}

\section{Introduction}
How long can a principal graph follow a path before it branches?
We say that a finite-index subfactor of \(\mathrm{II}_1\) factors is
\emph{\(s\)-supertransitive} if its box spaces in both shadings agree
with Temperley--Lieb through level \(s\). We write \(I\) for the index
and take \(s\) to be the largest such level, assumed finite.

At finite depth and index \(I>4\), the largest such level always
exists (Appendix~\ref{lean}).

\begin{samepage}
\begin{theorem}\label{index}
Let \(s\) be the supertransitivity of a finite-depth subfactor of index \(I>4\).
\begin{enumerate}
\item[\textup{(i)}] \textbf{Uniform bound.} For every \(I>4\),
\[
 s+1<\exp(6I).
\]
\item[\textup{(ii)}] \textbf{Asymptotic bound.} For every \(\varepsilon>0\) there is a threshold
\(I_0(\varepsilon)>4\) such that every finite-depth subfactor of index
\(I\ge I_0(\varepsilon)\) satisfies
\[
 \log(s+1)\le (1+\varepsilon)I.
\]
\end{enumerate}
\end{theorem}
\end{samepage}

Can one bound \(s\) independently of the index? This question
\cite[\S3.1]{AMP} remains open. Theorem~\ref{index}(i) shows that
any sequence of finite-depth subfactors of index greater than four
with \(s\to\infty\) must also have \(I\to\infty\).

For example, attach a path of length \(r\) to a chosen vertex of a
fixed finite connected graph and root the result at the free end.
If this is the principal graph of a subfactor of index \(I>4\),
then \(s\ge r\). Evaluating the adjacency eigenvector equation
at a vertex where the dimension is largest gives
\(\sqrt I\le\max_x\deg(x)\). If the original graph has maximum
degree \(D\), the new maximum degree is at most \(\max(2,D+1)\).
Thus Theorem~\ref{index}(i) gives \(r+1<\exp(6\max(2,D+1)^2)\).
Calegari, Morrison and Snyder \cite[Theorem 1.0.3]{CMS} proved
that for all sufficiently large \(r\) the resulting graph can be
a principal graph only if it is a Dynkin diagram of type \(A\) or
\(D\), regardless of the choice of root.

\paragraph{Why the degree of the index matters.}
The bounds are immediate for \(s=0\), so suppose \(s\ge1\).
At finite depth the dimension vector of either principal graph
is an eigenvector of adjacency with eigenvalue \(\sqrt I\).
Thus \(I\) is an eigenvalue of the square of an integral matrix. All its conjugates are therefore squared spectral
values. We will bound the degree \(E=[\mathbb Q(I):\mathbb Q]\) in
two ways.
\begin{itemize}
\item A long initial string determines many higher Frobenius--Schur
indicators. Proposition~\ref{degree} turns these identities into
\(s\le576E(I-1)^2\log^2(32E(I-1))\). Thus \(s\) can be very large compared with \(I\) only if the
Galois orbit is large too.
\item The same string forces every conjugate other than \(I\) into
a short interval near zero. Since \(I\) is a cyclotomic integer,
this separation limits the size of its orbit. Section~\ref{arithmetic}
shows that for large \(I\) and \(s+1\ge e^I\) the interval has
length at most \(3+\sqrt I\), giving \(\log E\le(1+o(1))I\).
\end{itemize}
Substitution gives Theorem~\ref{index}(ii). To obtain part~(i)
we also need explicit estimates at small indices.

The spectral estimate behind the second step works even at infinite
depth. Write \(\delta=\sqrt I=q+q^{-1}=2\cosh u\), where \(q=e^u>1\).

\begin{theorem}\label{spectral}
At finite or infinite depth, suppose \(I>4\) and \(29\le s<\infty\). On either principal
graph, write \(|t|=2\cosh v\) with \(v>0\) for a spectral
value of adjacency \(t\) satisfying \(2<|t|<\delta\). Then
\[
                   2v\le(1+28/s)u.
\]
At infinite depth the adjacency norm is at most
\(2\cosh((1+28/s)u/2)<\delta\).
\end{theorem}

Let \(n=s+1\) be the first level at which the box spaces differ from
Temperley--Lieb. The proof separates the spectral argument from
the small-index classification. In the setting of Theorem~\ref{spectral},
if \(q^n\ge2n+1\) and \(u/2\le v<u\), the spectral argument alone gives
\[
 e^{(2v-u)s}\le 1024\,\delta^5 q^4/(q-1)^4 .
\]

The classification through index \(21/4\) implies that in the range
\(4<I\le21/4\) the first discrepancy, if it exists, occurs by level
eight \cite[Theorem~A and \S3.1, after Question~2]{AMP}.
Extended Haagerup attains \(s=7\). Thus \(s\ge8\) forces \(I>21/4\)
and hence \(q>1.7\), since \(1.7+1/1.7<\sqrt{21/4}\).
For \(n\ge30\) this gives \(q^n\ge2n+1\) and bounds the right
hand side by \(q^{28}\). Taking logarithms gives the claimed
inequality for \(v\ge u/2\). For \(v<u/2\) it is immediate.

To see the scale of the theorem, put \(\eta=28u/s\). Then
\[
 t^2=2+2\cosh(2v)\le 2+2\cosh(u+\eta)
       \le 2+e^\eta\sqrt I .
\]
As \(I\to\infty\) with \(\log I=o(s)\), we have \(\eta=o(1)\),
giving the estimate in the abstract. Values with \(|t|\le2\)
automatically satisfy that estimate. In the setting of quantum
permutations, McCarthy \cite[\S6.3]{McC} and Banica \cite{BG}
use related comparisons to exclude an interval of spectral values
below the dimension of the permutation representation.
Our argument uses a simple object that must reappear two steps after
its first occurrence. Its two appearances force a variance that we can
also estimate from above by positivity.

Appendix~\ref{lean} gives the precise hypotheses of the Lean proofs
and a guide to their statements.

\section{A measure attached to a spectral value}

Fix a spectral value \(t\) as in Theorem~\ref{spectral}.
The initial string determines the first \(s\) moments of the
measure we construct below. At level \(s+2\) a simple summand from
level \(s\) reappears. In the next section we will see why this
forces a discrepancy in the moments, and how positivity bounds it.

\subsection{The strand recurrence}
For the spectral argument we assume \(I>4\) and \(s\ge29\). The
constructions of this section need only \(s\ge1\). Thus the
subfactor is irreducible, hence extremal, and its standard invariant
is spherical. We work with the rigid unitary two-object category
generated by the basic bimodule \(U\) and its conjugate, with the
standard spherical trace.
The two graphs correspond to the two choices of source for the simple
bimodules. Edges record tensoring on the right by the compatible strand,
with multiplicity. Write \(d_x\) for statistical dimension. Thus
\(\sum_{e:x\to y}d_y=\delta d_x\), where the sum runs over all edges out
of \(x\), and adjacency has norm at most \(\delta\) by the Schur test.
A word of length \(j\) consists of alternating strands. We suppress bars
on individual strands when the shading determines them.

Define the monic polynomials \(p_j\) by
\(p_0=1,\ p_1(y)=y,\ p_{j+1}(y)=yp_j(y)-p_{j-1}(y)\). On either shading
the Jones--Wenzl summand \(f_j\) of the length \(j\) word has dimension
\[
 D_j=p_j(\delta)=\sinh((j+1)u)/\sinh u,\qquad f_j U=f_{j+1}\oplus f_{j-1}
 \quad(j\ge1).
\]
We recall how to obtain the splitting rule directly by taking
kernels. This is the argument used in Lean. It works for any
self-dual generator \(T=U\oplus\bar U\) for which right tensoring
multiplies dimensions by \(\delta\ge2\).

At stage \(j\) the objects \(X,Y\) will be \(f_j,f_{j-1}\), with
\(f_{-1}=0\). The map \(p:XT\to Y\) will remove the previous summand.
Start with \(X=f_0\) a simple root, \(Y=0\), and
\(p:X T\to Y\) zero. The only pairs of endomorphisms \((a,b)\)
with \(p(a\otimes1)=bp\) are common scalars. Whenever this holds
and \(X\ne0\), the map \(p\) is a split epimorphism. Indeed choose
\(g\) with \(pgp=p\) by semisimplicity. The pair \((1,pg)\)
forces \(pg=1\).

Put \(Z=\ker p\) and bend its inclusion \(i:Z\to XT\) to
\(q:ZT\to X\) by self-duality. The scalar property passes to
\(q\). A commuting pair \((c,a)\) for \(q\) satisfies
\(ic=(a\otimes1)i\) by naturality. Thus \(a\otimes1\) descends
to an endomorphism \(b\) of \(Y\). Now \(a,b\) are a common scalar,
and injectivity of \(i\) gives the same scalar for \(c\).
Finally \(\dim X>\dim Y\) implies
\(\dim Z=\delta\dim X-\dim Y>\dim X\).
Iterating with \((Z,X,q)\) gives the required summands. The
splitting rule determines their isomorphism classes by cancellation.

\subsection{Detecting the first split}
Write \([X:Y]=\dim\operatorname{Hom}(X,Y)\). This is symmetric by
semisimplicity and counts copies of \(Y\) in \(X\) when \(Y\) is
simple. Let \(e,e'\) be the two simple units and write \(T=U+\bar U\)
in the split Grothendieck ring. Products with incompatible endpoints
are zero. Thus \(eT=Te'\) and \(e'T=Te\).

We first check that the box dimensions agree on both shadings.
For \(j>0\), fold the word and move its first letter across
the cut. Self-duality of \(T\) gives
\[
 [e:eT^{2j}]=[Te:e'T^{2j-1}]=[e'T:e'T^{2j-1}]
             =[e':e'T^{2j}].
\]

The two ends of the display are the dimensions of the two
\(j\)-box spaces.

Fix either root \(e\), write \(P_k=eT^k\), and let \(C_j\) be the
\(j\)th Catalan number. We claim that
\[
       [f_j:f_j]=1+b_j-C_j\qquad(0\le j\le n),
       \qquad b_j=[P_j:P_j].
\]
In particular \(f_0,\ldots,f_{n-1}\) are simple, and \(f_n\) splits.
The restriction \(j\le n\) matters because the proof uses agreement
at every earlier level.

To prove the claim, compare \(H(a,k)=[f_a:P_k]\) with the number
\(h(a,k)\) of length \(k\) walks from \(0\) to \(a\) on the
nonnegative integers. Both satisfy
\[
 H(1,k)=H(0,k+1),\qquad
 H(a+2,k)=H(a+1,k+1)-H(a,k).
\]
For \(H\) this follows by moving a strand across the Hom space,
and for \(h\) by considering the last step. On \(a+k=2j\) their
difference at \(a=0\) is \(b_j-C_j\), by folding the word in
half and counting Dyck paths. The subtracted term in the recurrence
lies on the preceding even diagonal. Consequently the difference
vanishes on all even diagonals below \(2n\) and is constant on
\(a+k=2n\). In particular \([f_{2j}:f_0]=b_j-C_j\) for \(1\le j\le n\).

Finally the strand rule and reciprocity give
\[
 [f_{a+1}:f_{b+1}]-[f_a:f_b]=[f_{a+b+2}:f_0].
\]
Indeed for \(b>0\) moving a strand replaces \((a,b)\) on the left
by \((a+1,b-1)\), and \(b=0\) is the strand rule itself.
Take \(a=b=j-1\) and sum from \(1\) to \(j\). All the differences
before the last vanish, since \(b_i=C_i\) for \(i<j\le n\).
The initial value \([f_0:f_0]=1\) gives the claim.

\subsection{Coefficients of an approximate eigenvector}
Fix one graph. Work in the complex span of the simple classes of
all four source and target types. The unit is \(e+e'\) and
involution takes duals.
For \(T=U+\bar U\), the element \(p_j(T)\) is the sum of both \(f_j\)'s.
For each simple \(z\), write \(N_z(a,b)=[az:b]\) for its right
multiplication matrix on the graph. Associativity gives
\(N_xN_y=N_{xy}\), extending the notation by linearity, and
reciprocity gives \(N_{\bar x}=N_x^*\). In particular \(N_T\) is the
adjacency matrix \(A\). If \(P_b\) projects onto vertices ending on
side \(b\), multiplication by the summand \(f_j\) starting on that
side has matrix \(P_b p_j(A)\).

By bipartiteness we may take \(t=2\cosh v>2\) in the spectrum.
The spectral theorem and truncation give finitely supported real
vectors \(\xi\) with \(\|\xi\|^2=2\) and
\(\|A\xi-t\xi\|\to0\). This normalization makes
\(\|P_b\xi\|^2\to1\) on each side. Indeed,
\(t\|P_b\xi\|^2=\langle P_b\xi,A P_{1-b}\xi\rangle+o(1)\),
and the inner product is the same for both choices of \(b\).

The dimension equations for \(z\) and \(\bar z\) give
\(\|N_z\|\le d_z\) by the Schur test. Only countably many simple
classes occur in powers of \(T\), so we may take a diagonal
subsequence along which all the following limits exist. Set
\[
 c_z=\lim\langle\xi,N_z\xi\rangle,\qquad \ell_z=c_z/d_z.
\]
Since \(N_z\) uses only one input and one output parity, \(|\ell_z|\le1\).
The formal proof takes the same limits along a single nonprincipal
ultrafilter, which also works for an arbitrary set of labels.

For either initial shading let \(m_z\) denote the multiplicities
in its \(f_j\) and put \(b_z=m_zd_z/D_j\). On each side
\[
             \sum_z b_z \ell_z=\mu_j:=p_j(t)/D_j.
\]
Indeed \(\sum_z b_z=1\) by the dimension formula, and
\(\sum_z m_z c_z=p_j(t)\) by applying \(P_b p_j(A)\) to the
approximate eigenvectors. If \(f_j\) is simple, the mean \(\mu_j\)
is the value of \(\ell_z\) at its single summand. We now need the
corresponding second moments.

\subsection{Positivity of the second moments}
For a group, the pointwise square of a real positive definite function
is positive definite. Here we need a version of this assertion for the
algebra of simple classes. The dimension weights and the two units
determine the normalization.
\begin{lemma}\label{positive}
The functional \(\Phi(z)=c_z^2/(2d_z)\) on simple classes is a state.
Its restriction to polynomials in \(T\) is represented by a probability
measure on \([-\delta,\delta]\).
\end{lemma}
\begin{proof}
We first prove a Gram matrix identity, then apply it to two copies
of the approximate eigenvector. The kernel is related to the primary
three-matrix of \cite[\S3]{HLPW}.
For triples of simples \(a=(a_1,a_2,a_3)\) ending at a common
object and with fixed respective sources, the kernel
\[
             K(a,b)=\sum_z \frac{1}{d_z}
                     \prod_{i=1}^3 [a_i z:b_i]                 \tag{P}
\]
is positive semidefinite. The common end can differ between
triples. To see this, cyclically index the three positions.
Make the invariant vector in
\(\bigotimes_i(a_i\bar a_{i+1})\) by joining each dual pair
with a standard cup, with the outer pair surrounding the other
two. For simples \(p_i\) and orthonormal coisometries
\(I_i:a_i\bar a_{i+1}\to p_i\), apply \(\bigotimes I_i\) to
this vector, obtaining \(v_{a,I}\) in
\(\operatorname{Hom}(1,p_1p_2p_3)\). For each triple of \(p_i\)
take the matrix
\[
       Q_a(p)=\frac{\sum_I v_{a,I}v_{a,I}^*}
                           {\sqrt{d_{p_1}d_{p_2}d_{p_3}}}.
\]
The vectors \(Q_a=(Q_a(p))_p\) lie in the same direct sum of
Hilbert--Schmidt spaces because we fixed the sources. We claim that
\[
 \langle Q_a,Q_b\rangle
 =\sum_{p,I,J}\frac{|\langle v_{a,I},v_{b,J}\rangle|^2}
                         {d_{p_1}d_{p_2}d_{p_3}}=K(a,b).
\]
The first equality is the trace pairing of rank-one operators.
For the second we change the orthonormal bases in the sum.

\paragraph{Writing the inner product as a trace.}
Bend \(I_i\) on the right to get a map
\(u_i:a_i\to p_i a_{i+1}\), and similarly write
\(v_i:b_i\to p_i b_{i+1}\) for the bend of \(J_i\).
Closing the remaining strand of the composite
\((1_{p_1p_2}\otimes u_3)(1_{p_1}\otimes u_2)u_1\)
gives \(v_{a,I}\). For each comparison of equal output labels
use the map
\[
 \bar a_i b_i \xrightarrow{1\otimes v_i}
 \bar a_i p_i b_{i+1} \xrightarrow{\widetilde u_i\otimes1}
 \bar a_{i+1} b_{i+1},
\]
where \(\widetilde u_i:\bar a_i p_i\to\bar a_{i+1}\) is the
conjugate rotation of \(u_i\). In the composite of these maps the
contraction \(\widetilde u_i\) passes the next \(v_{i+1}\)
by tensor interchange. Doing this successively groups all three
\(v\)'s on the input side and all three contractions on the output
side. In the categorical trace, close \(\bar a_1\) first.
By naturality of partial trace this closes just the contractions,
giving \(v_{a,I}^*\) tensored with \(1_{b_1}\). Closing \(b_1\)
now gives \(\langle v_{a,I},v_{b,J}\rangle\).
Unequal output labels lie in orthogonal summands.

\paragraph{Evaluating the trace sum.}
Each comparison map is the bend of \(I_i^*J_i\).
Bending preserves the
unnormalized trace inner product by the conjugate equations
and sphericality. As \(p_i,I_i,J_i\) vary, the maps before
bending divided by \(\sqrt{d_{p_i}}\) are a full orthonormal
basis by semisimplicity. Thus the Gram entry is the sum of
squared moduli of cyclic traces over three independent
orthonormal bases of the bent Hom spaces. This sum is the squared
norm of the trilinear form
\((\phi_1,\phi_2,\phi_3)\mapsto\operatorname{Tr}(\phi_3\phi_2\phi_1)\),
so it is independent of the bases. Choose normalized matrix units
on simple blocks. Only a common simple \(w\) with matching
multiplicity indices contributes. The trace contributes \(d_w\)
and the three normalizations contribute \(d_w^{-3/2}\), giving
\(1/d_w\) after squaring. The three multiplicities are
\([\bar a_i b_i:w]=[a_i w:b_i]\), proving (P).

\paragraph{Applying the kernel.}
We can now check positivity of \(\Phi\).
For a finite linear combination \(B=\sum_a B_a a\), expand
\(\Phi(B^*B)\) before taking limits, using finitely supported
approximate eigenvectors. Up to the factor \(1/2\) this is (P)
on the coefficients \(B_a\xi_b\xi_c\) for triples \((a,b,c)\)
ending at a common object, summed separately over sources.
Here \([\bar a a':z]=[az:a']\). The two simple units each have
\(c_z=d_z=1\), so \(\Phi(1)=1\).

\paragraph{The representing measure.}
On the polynomial algebra generated by \(T\) the even moments
are bounded by \(\delta^{2j}\) in degree \(2j\), since
\(\Phi(z)\le d_z/2\). For each polynomial \(P\), the triangle inequality thus bounds
\(r_j=\|T^jP(T)\|/\delta^j\) uniformly in the moment seminorm.
Cauchy--Schwarz gives \(r_j^2\le r_0r_{2j}\), so \(r_1\le r_0\)
by iteration, even if \(r_0=0\). Thus multiplication by \(T\)
descends to the quotient by null vectors with norm at most \(\delta\).

On completion, the spectral measure of this bounded self-adjoint
operator at the class of the constant polynomial \(1\) gives the
desired probability measure. The formal proof uses the finite
compressions of the same operator, as explained in Appendix~\ref{lean}.
\end{proof}

\section{The return of the last simple strand}
\begin{proof}[Proof of Theorem~\ref{spectral}]
We compare two estimates for the same variance. The lower bound
comes from a summand that returns at level \(n+1\). For the upper
bound we choose a nonnegative polynomial of degree \(n+1\) that
uses the known moments below level \(n\) and controls the unknown
moment at level \(n\).

\paragraph{The returning summand.}
Let \(\nu\) be the measure of Lemma~\ref{positive}. On each
shading the coefficients \(\ell_z\) in \(f_j\) have weighted
mean \(\mu_j=p_j(t)/D_j\). The integral of \(p_j\) records their
second moment, averaged over both shadings and multiplied by \(D_j\).
Subtracting the square of the mean gives
\[
 \begin{aligned}
 \int p_j\,d\nu &= M(p_j)+\Delta_j,\qquad M(p_j)=p_j(t)^2/D_j,\\
 \Delta_j&=\tfrac12\sum_{\text{shadings}}\sum_z
                      m_zd_z(\ell_z-\mu_j)^2 .
 \end{aligned}
\]
Since the \(p_j\) form a basis, the displayed values determine a
linear functional \(M\) on polynomials. For \(j<n\) each \(f_j\)
is simple, so \(\Delta_j=0\).

On either shading \(B=\dim\operatorname{End}(f_n)\ge2\)
by the first split formula above. We only need to find one copy
of \(f_{n-1}\) in \(f_{n+1}\). Indeed, appending the compatible
strand and using reciprocity gives
\[
 1+[f_{n+1}:f_{n-1}]
 =[f_n U:f_{n-1}]
 =[f_n:f_n\oplus f_{n-2}]
 = B+[f_n:f_{n-2}]\ge 2 .
\]
This is just the strand recurrence twice, with the last overlap
contributing a nonnegative term. The returning copy has dimension
\(D_{n-1}\) and still carries the coefficient \(\mu_{n-1}\), since the
coefficient depends only on its simple class. Keeping this one term
on each shading cancels the factor \(1/2\) and gives
\[
               \Delta_{n+1}\ge D_{n-1}(\mu_{n-1}-\mu_{n+1})^2.
\]

Assume \(v\ge u/2\), since otherwise the conclusion is immediate. Put
\(a=u-v>0\). On \(u/2\le x\le u\) the logarithmic derivative of
\(\sinh((n+2)x)/\sinh(nx)\) is at least
\(2-2n/(\exp(nu)-1)\ge1\). Hence \(\mu_{n+1}/\mu_{n-1}\le e^{-a}\).
Since \(p_j(t)\ge e^{jv}\) and \(D_j\le q^j/(1-q^{-2})\), we obtain
\[
 \Delta_{n+1}\ge(1-q^{-2})e^{(2v-u)s}(1-e^{-a})^2 .
\]

\paragraph{Separating the growing term.}
The preceding lower bound grows like \(e^{(2v-u)s}\) for fixed
\(u/2<v<u\). We need an upper bound independent of \(n\),
with the same factor \((1-e^{-a})^2\) even as \(v\) approaches \(u\).
Put \(y_0=2\cosh(2v-u)\). The hyperbolic product identity gives
\[
 M(p_j)=\frac{\sinh u\,\sinh(2v-u)}{\sinh^2v}p_j(y_0)+R_j,
 \qquad R_j=\frac{\sinh^2((j+1)a)}{D_j\sinh^2v}.
\]
The identity follows upon multiplying by \(D_j\sinh^2 v\) and using
\(\sinh^2 x-\sinh^2 y=\sinh(x+y)\sinh(x-y)\), with the continuous
interpretation at \(2v=u\).
The remainder admits a bound independent of the polynomial degree.
For \(m=j+1\), monotonicity of \(\sinh(mx)/\sinh x\) on the positive axis gives
\[
 R_j=\frac{\sinh^2(ma)}{D_j\sinh^2 v}
 \le \frac{\sinh^2 a}{\sinh^2 v}\,
       \coth(u/2)\tanh(mu/2)
 \le \frac{4q^2(q+1)}{(q-1)^3}(1-e^{-a})^2 .
\]
Indeed \(\sinh a/(1-e^{-a})=(e^a+1)/2\le\sqrt q\),
\(q/\sinh^2(u/2)=4q^2/(q-1)^2\) and \(\coth(u/2)=(q+1)/(q-1)\).
These last two factors are below \(24\) and \(4\) for \(q\ge1.7\).
Write \(R=4q^2(q+1)(1-e^{-a})^2/(q-1)^3\). We now eliminate the evaluation at \(y_0\)
while retaining control of the coefficients at degrees \(n,n+1\).

\paragraph{A polynomial that vanishes at \(y_0\).}
Take \(h=\lfloor(n-3)/2\rfloor\) and put
\[
 H=(y-y_0)^2(p_h-p_{h-2})^2,\qquad
 r=n+1-(2h+2)\in\{2,3\},\qquad P=(y+\delta)^r H .
\]
The reason for taking the difference is that its square has just
three terms, \((p_h-p_{h-2})^2=p_{2h}-p_{2h-2}+2\).
By the recurrence, multiplication by \(y\) at most doubles the sum
of the absolute values of the coefficients in the \(p_j\) basis.
Thus this sum for \(H\) is at most \(4(2+\delta)^2\le16\delta^2\).
Since \(y_0\le\delta\), \(\deg H<n\) and \(H(y_0)=0\),
\(\int H\,d\nu=M(H)\le16\delta^2 R\).
Likewise \(|M(P)|\le(2\delta)^r16\delta^2 R\).

The factor \((y+\delta)^r\) brings the degree up to \(n+1\)
and makes the unknown variance at degree \(n\) work in our favor.
Since \(H\) is monic of degree \(2h+2\) and its next coefficient
is \(-2y_0\), the top two coefficients of \(P\) are \(1\) and
\(r\delta-2y_0\ge0\). These are also its top coefficients in the
\(p_j\) basis, by parity and monicity.
All lower variances vanish, so
\[
 \int P\,d\nu-M(P)
 =\Delta_{n+1}+(r\delta-2y_0)\Delta_n\ge\Delta_{n+1}.
\]
Since \(0\le P\le(2\delta)^r H\) on the support of \(\nu\),
\[
 \Delta_{n+1}\le (2\delta)^r\int H\,d\nu+|M(P)|\le256\delta^5 R .
\]
\paragraph{Comparing the bounds.}
Cancel the common positive factor \((1-e^{-a})^2\).
Dividing by \(1-q^{-2}\) gives the classification-independent
comparison above, since the derivative estimate required only
\(q^n\ge2n+1\). For \(q\ge1.7\) this last condition holds at \(n=30\)
and persists by induction. Now use \(R\le96(1-e^{-a})^2\).
As \(\delta\le1.35q\) and \(1-q^{-2}>0.65\), we obtain
\[
                 e^{(2v-u)s}<170000 q^5 < q^{28}.
\]
This proves the claim and gives strict isolation since \(s>28\).

\paragraph{Excluding the endpoints at infinite depth.}
Put \(b=2\cosh((1+28/s)u/2)\). We have shown that the spectrum
lies in \([-b,b]\cup\{-\delta,\delta\}\) and that \(b<\delta\).
If an infinite graph had norm \(\delta\), one of \(A,-A\) would
have \(\delta\) in its spectrum. Continuous functional calculus with
\(x\mapsto\max(x-b,0)\) gives a nonzero operator whose range consists
of \(\delta\)-eigenvectors. For a nonzero such vector \(w\), the ratios
\(|w_x|/d_x\) attain their positive maximum \(M\) on a finite set,
since \(w\in\ell^2\) and \(d_x\ge1\). At such a vertex, counting edges with multiplicity,
\[
 \delta |w_x|\le\sum_{y\sim x}|w_y|
 \le M\sum_{y\sim x}d_y=M\delta d_x=\delta |w_x|.
\]
Every neighbor is therefore also a maximum. On an infinite connected
graph this is impossible. Thus the norm is at most \(b\).

\end{proof}

\section{Indicators force a large degree}
\begin{proposition}\label{degree}
At finite depth, suppose \(I>4\) and \(s\ge2\). Put \(d=I-1\), \(E=[\mathbb Q(I):\mathbb Q]\).
Then \(s\le576Ed^2\log^2(32Ed)\).
\end{proposition}
\begin{proof}
We will construct a positive measure on roots of unity with total
mass \(d\), first moment zero and moments \(2,\ldots,s\) all equal
to one. The higher moments force mass near \(1\). The first moment
then forces cancellation elsewhere. The field degree \(E\) controls
how much cancellation is possible, because the atoms occur in
Galois orbits.

\subsection{From the initial string to a measure}
Work in the even part \(\mathcal C\) generated by \(U\bar U\).
The cap splits off the unit, with section the cup divided by
\(\delta\). Its kernel \(X=f_2\) has dimension \(I-1>0\).
Since the endomorphism algebra of \(U\bar U\) has dimension two,
\(X\) is simple and distinct from the unit. Dualizing
\(U\bar U=1\oplus X\) shows that \(X\) is self-dual, and expanding
powers of this sum shows that \(X\) generates \(\mathcal C\).
The positive pivotal dimension character is the Frobenius--Perron
character by uniqueness.

\paragraph{The field of dimensions.}
Write \(D\) for the dimension vector. It is the unique real
\(d\)-eigenvector of the fusion matrix of \(X\) normalized at the unit.
Indeed for any such vector \(v\), each ratio \(v_y/D_y\) is a weighted
average of the neighboring ratios. Every simple \(y\) has a path
back to the unit, since \(y^\vee\) occurs in some \(X^j\), so that
\(X^jy\) contains the unit. Both extrema therefore equal the ratio
at the unit. Now choose a
\(K\)-linear retraction of \(\mathbb R\) onto \(K=\mathbb Q(d)=\mathbb Q(I)\).
Applying it coordinatewise to \(D\) preserves the eigenvector equation
and normalization, so all simple dimensions lie in \(K\).
The squared principal graph adjacency is an integer matrix with
eigenvalue \(I\), proving integrality.

\paragraph{Counting fixed matchings.}
Use the symmetric self-duality of \(U\oplus\bar U\) pairing the two
summands. Put \(A=U\bar U=1\oplus X\). For \(1\le j\le s\),
the indicator \(\nu_j(A)\) is the trace of pivotal rotation \(R\)
on \(\operatorname{Hom}(1,A^j)\). The action of the Temperley--Lieb
diagram algebra on the length \(j\) word preserves the Markov trace.
Indeed a free strand multiplies the trace by \(\delta\), while
closing the last cup-cap against the new strand leaves the original
trace unchanged. These two rules and the value one on the empty
word characterize the trace.
The diagram action is therefore faithful. An element in its kernel
would pair to zero with every diagram under the Markov trace,
whose pairing is nondegenerate for \(\delta\ge2\).
Both algebras have dimension \(C_j\), so bending the \(j\)-box
space gives a basis indexed by noncrossing matchings on \(2j\)
points. Cut off the first two points and view the rest of the
diagram as a rectangle with two inputs. Pivotal rotation moves
the cup joining those inputs to the first pair around to the
other side, leaving the rectangle unchanged. Thus on matchings
it moves the first pair to the end. An innermost
arc joins consecutive points. If the matching is fixed, all
translates of this arc by two places belong to it, and they cover
the boundary. Thus for \(j\ge2\) there are just two fixed matchings,
\[
 (0,1),(2,3),\ldots,(2j-2,2j-1)
 \quad\text{and}\quad
 (1,2),(3,4),\ldots,(2j-1,0).
\]
For \(j=1\) they coincide.

To pass from \(A\) to \(X\), here is a short proof of additivity.
For a projection \(p\) onto a summand \(B\) write \(p_i\) for its
action on letter \(i\), numbered from \(1\). Naturality and
cyclicity of trace give \(\nu_j(B)=\operatorname{Tr}(R p_1\cdots p_j)\).
When \(1\le i<j\), slide the last projection past the rotation:
\[
 \operatorname{Tr}(R p_{i+1}p_1\cdots p_i)
 =\operatorname{Tr}(p_i R p_1\cdots p_i)
 =\operatorname{Tr}(R p_1\cdots p_i).
\]
Here \(R p_{i+1}=p_i R\), and the last equality uses \(p_i^2=p_i\).
Thus the trace depends linearly on a single copy of \(p\).
The two summand projections add to the identity, and rotation
on the unit is the identity on a line. Subtracting its contribution
gives \(\nu_1(X)=0\) and \(\nu_j(X)=1\) for \(2\le j\le s\).

\paragraph{The twist measure.}
Let \(F\) be the forgetful functor from the Drinfeld center and
\(\mathcal I\) its right adjoint. The indicator formula \cite[Theorem 4.1]{NS}
gives \(\operatorname{Tr}(\theta_{\mathcal I X}^j)=(\dim\mathcal C)\nu_j(X)\).
By naturality, each simple summand \(Z\) contributes its dimension
times \(\theta_Z^j\) to the trace, once per copy. Thus we place mass
\([FZ:X]\dim Z/\dim\mathcal C\) at \(\theta_Z\). The twists are roots
of unity by Vafa's theorem \cite{Vafa,Etingof} (see the appendix). The masses lie in \(K\) since \(F\) preserves dimensions,
and sum to \(d\). Indeed the adjunction
gives \([FZ:X]=[\mathcal I X:Z]\), so the numerator summed over \(Z\)
is \(\dim F\mathcal I X\). The underlying object is
\(\bigoplus_v v X\bar v\) over the simples \(v\), of dimension
\(d\sum_v d_v^2=d\dim\mathcal C\).
The resulting positive measure \(\rho\) satisfies
\[
\int 1\,d\rho=d,\qquad \int z\,d\rho=0,\qquad
\int z^j\,d\rho=1\quad(2\le j\le s).
\]
Negative moments follow by complex conjugation because the masses are real.

Let \(m\) be a common multiple of the twist orders, so that
\(\theta_Z^m=1\) for all \(Z\). The twist formula gives
\(\nu_m(X)=\int z^m\,d\rho=d\). Since the rotation on \(m\)
letters has \(m\)th power the identity, its trace is a sum of
\(m\)th roots of unity. Thus \(L=\mathbb Q(\zeta_m)\) contains
both the support and \(K=\mathbb Q(d)\). This gives the
cyclotomicity we need directly from the indicator formula
(compare \cite[Corollary 8.53]{ENO}).

\paragraph{Averaging over the Galois group.}
Let \(H=\operatorname{Gal}(L/K)\). Average the measure by moving its atoms under \(H\), keeping their masses unchanged. Each of the displayed moments is fixed, since the masses and the moments are fixed by \(H\). Hence we may take \(\rho\) invariant under this permutation action. Write
\[
A(z)=|H|^{-1}\sum_{\sigma\in H}\sigma(z)
\]
for the orbit average. Invariance gives \(\int A\,d\rho=\int z\,d\rho=0\). Our aim is
to bound \(s\) by estimating the contribution of \(z=1\) and the
sum of squares of the other orbit averages.

\subsection{Concentration at the identity}

We first bound the fraction of each orbit in a short arc about \(1\).
Write \(\alpha(z)\in[0,1/2]\) for the distance of the argument divided by \(2\pi\) to the nearest integer. For any nonidentity root of order \(a\), the fraction of its orbit with \(\alpha\le y\), \(0<y\le1\), is at most
\[
\tag{F1}14 E y\log(\mathrm e/y).
\]
Indeed \(H\) has index \(E\) in the full Galois group, which
acts transitively on the primitive \(a\)th roots. Each \(H\)-orbit
therefore contains at least \(\varphi(a)/E\) of them. If \(a\le y^{-2}\), there are at most \(2ay\) candidates and
\[
a/\varphi(a)\le \zeta(2)\prod_{p\mid a}(1+1/p)\le 2(1+\log a).
\]
If \(a>y^{-2}\), inclusion-exclusion bounds the number by \(2y\varphi(a)+2\cdot 2^{\omega(a)}\), with \(\omega\) counting distinct prime factors. Here \(2^{\omega(a)}\sqrt a/\varphi(a)\le6\), since only primes 2, 3 and 5 have \(2\sqrt p/(p-1)>1\) and their product of factors is below 6. This proves (F1).

\paragraph{Mass at \(1\).}
Consider the normalized geometric sum and its square
\[
 B(w)=\frac1s\sum_{j=0}^{s-1}w^j,\qquad F(w)=|B(w)|^2 .
\]
On the one hand, expanding the square and using the moments gives
\[
 \int F\,d\rho=\frac{sd+2\sum_{j=2}^{s-1}(s-j)}{s^2}
              =1+(d-3)/s+2/s^2\ge1.
\]
On the other hand, \(F(z)\le\min(1,(2s\,\alpha(z))^{-2})\) off the
identity. Its average over each nonidentity orbit is at most
\(28 E\log(\mathrm e s)/s\). Indeed (F1) bounds the contribution
from \(\alpha\le1/s\) by \(14 E\log(\mathrm e s)/s\). On the arc
\(2^l/s<\alpha\le2^{l+1}/s\) we gain a factor \(4^{-l-1}\) from \(F\)
and lose at most \(2^{l+1}\) in (F1). Summing \(2^{-l-1}\) over
\(l\ge0\) gives the same bound for the remaining arcs.

If \(s<256Ed\log(256Ed)\), the proposition follows from
\(\log(256Ed)\le2\log(32Ed)\) and \(d>3\).
Suppose therefore that \(s\ge256Ed\log(256Ed)\). Then \(28 E d\log(\mathrm e s)/s\le1/4\) by monotonicity and \(\log(\mathrm e x\log x)\le2\log x\) for \(x\ge256\). Since \(\rho\) is constant on each orbit, all nonidentity atoms
together contribute at most \(1/4\)
to the integral. Applying (F1) with \(y=1/s\) also bounds their
mass in the central arc by \(14Ed\log(\mathrm e s)/s\le1/8\). We obtain
\[
\tag{F2}
\rho(\{1\})\ge3/4,\qquad \rho(0<\alpha<1/s)\le1/8.
\]

\paragraph{Mass of a single atom away from \(1\).}
The prescribed moments through order \(s\) agree with those of
\[
 \delta_1+(d-1-2\cos\theta)\,\frac{d\theta}{2\pi}.
\]
Thus for any polynomial \(P\) of degree below \(s\) with \(P(1)=0\),
\[
 \int |P|^2\,d\rho=
 \int |P|^2(d-1-2\cos\theta)\,\frac{d\theta}{2\pi}
 \le(d+1)\|P\|_2^2
\]
with normalized circle norm. For \(\alpha(z)\ge1/s\), start with the
polynomial \(B(\bar z w)\), which is one at \(z\), and project off
\(B(w)\) to make it vanish at \(1\). This gives
\[
 P(w)=B(\bar z w)-B(\bar z)B(w),\qquad
 P(z)=1-F(z)\ge3/4,\qquad
 \|P\|_2^2=\frac{1-F(z)}s .
\]
Keeping the single atom at \(z\) on the left gives
\(\rho(\{z\})\le (d+1)/(s(1-F(z)))\le6d/s\).

\subsection{Orbit averages over all orders}

We now estimate the orbit averages that must cancel the mass
at \(1\). A separate estimate at each
order would count the same characters many times. Grouping them by
conductor lets us sum over all orders at a logarithmic cost.

For \(a\mid m\), let \(G_a=(\mathbb Z/a\mathbb Z)^\times\) and \(H_a\) be the image of \(H\). The characters of \(G_a/H_a\) inflate to characters of \(\operatorname{Gal}(K/\mathbb Q)\), of which there are only \(E\) in total. For a primitive \(a\)-th root \(z\),
\[
 A(z)=\frac1{\varphi(a)}
 \sum_{\chi\in\widehat{G_a/H_a}}\ \sum_{u\in G_a}\chi(u)z^u.
\]
The inner sum has modulus at most \(\sqrt{f_\chi}\), where \(f_\chi\mid a\) is the conductor, independent of the inflation. To check this, factor over prime powers by the Chinese remainder theorem. For a primitive character at \(p^v\), the Fourier coefficients
at unit frequencies have equal modulus by a change of variable.
Those at nonunits vanish, since the additive character then factors
through \(p^{v-1}\) and the multiplicative character sums to zero
on each fiber. Parseval therefore gives modulus \(p^{v/2}\). An imprimitive one gives zero by summing over lifts, except the trivial character at \(p\), which gives modulus one. In particular
\[
 |A(z)|\le E\sqrt a/\varphi(a)\le 2E a^{-1/4}.
\]
For the last inequality use \(\varphi(a)\ge a^{3/4}/2\) by multiplying local factors (only 2 and 3 have \(p^{1/4}(1-1/p)<1\)).

More importantly, as \(z\) varies over the primitive roots, the inner sums are scalar multiples of distinct multiplicative characters of the exponent. Orthogonality gives
\[
\sum_{\operatorname{ord}(z)=a}|A(z)|^2
\le \sum_{\chi\in\widehat{G_a/H_a}} f_\chi/\varphi(a).
\]
Summing over orders \(a\mid m\) up to \(M\) and grouping by the \emph{same inflated character} gives
\[
\tag{F3}
\sum_{\substack{z^m=1\\\operatorname{ord}(z)\le M}}|A(z)|^2
\le \sum_{\chi:f_\chi\le M}
\frac{f_\chi}{\varphi(f_\chi)}\sum_{b\le M/f_\chi}\frac{1}{\varphi(b)}
\le \tfrac32 E(2+\log M)^2.
\]
Here \(\varphi(fb)\ge\varphi(f)\varphi(b)\), and \(\sum_{b\le M}1/\varphi(b)\le3(1+\log M)\) by expanding \(b/\varphi(b)=\sum_{l\mid b}\mu(l)^2/\varphi(l)\) and using \(\prod_p(1+1/(p(p-1)))\le\mathrm e\).

For the last inequality each character contributes at most
\(6(1+\log f_\chi)(1+\log(M/f_\chi))\le\tfrac32(2+\log M)^2\).

\paragraph{Cancellation.}
Take \(M=(16Ed)^4\). For orders above \(M\), \(|A(z)|\le1/(8d)\), so they contribute at most \(1/8\) to the integral of \(A\). By orbit invariance \(\int A\,d\rho=\int z\,d\rho=0\). Let \(R\) consist of the atoms of order at most \(M\)
with \(\alpha(z)\ge1/s\). Since \(A(1)=1\) and \(|A|\le1\), (F2) gives
\[
 \left|\int_R A\,d\rho\right|\ge\frac34-\frac18-\frac18=\frac12.
\]
Cauchy--Schwarz, the bound on individual masses and (F3) now give
\[
 \frac14\le \rho(R)\sum_{z\in R}\rho(\{z\})|A(z)|^2
 \le d\cdot\frac{6d}{s}\cdot \tfrac32 E(2+\log M)^2 .
\]
Thus \(s\le36Ed^2(2+\log M)^2\le576Ed^2\log^2(32Ed)\).
\end{proof}

\section{One exceptional conjugate}\label{arithmetic}
\begin{proof}[Proof of Theorem~\ref{index}]
Put \(E=[\mathbb Q(I):\mathbb Q]\). By Proposition~\ref{degree}, whenever \(n\ge3\),
\[
             n\le 1+576 E (I-1)^2\log^2(32E(I-1)).                 \tag{1}
\]
We need an upper bound on \(E\). We will use only two facts about
\(I\). It is a cyclotomic integer, and all its other conjugates lie
in an interval \([0,W]\) much shorter than \([0,I]\).

To prove part~(i), suppose for a contradiction that \(n\ge e^{6I}\).
Then \(s\ge29\), so \(I>21/4\). Every conjugate other than \(I\)
is \(t^2\) for a spectral value with \(|t|<\sqrt I\). By
Theorem~\ref{spectral} we may take
\[
 W=2+1.0001\sqrt I.
\]
Indeed for \(|t|>2\) we have
\(t^2\le 2+2\cosh(u+28u/s)\le 2+\sqrt I\,e^{28u/s}\),
and \(28u/s\le1/11000\). For the last bound,
\(s\ge e^{6I}-1\ge(2I)^6-1\ge160000I\) and
\(2u\le e^{2u}-1\le I-1\).

Here is the arithmetic argument. First we express \(I\) as a short
sum of roots of unity with coefficients in a smaller cyclotomic field.
Over this field the orbit of \(I\) is small because a short sum
cannot be large at just one embedding. The cost of adjoining the
coefficient field determines the leading constant in part~(ii).

\subsection{A sparse expansion and a polynomial test}

Let \(V\) be the variance of the \(E\) conjugates of \(I\), including
\(I\) itself, and put \(D=V+1/4\). Choose an integer \(P\ge4D\),
\(P\ge2\), and write \(B=\prod_{p\le P}p\), the product over primes.
For \(E>1\) we claim that
\[
 I=c_0+\sum_{i=1}^l c_i\xi_i,\qquad
 c_i\in\mathbb Z[\zeta_B],\quad l\le2D-1,
\]
where \(c_1,\ldots,c_l\) are nonzero and \(1,\xi_1,\ldots,\xi_l\)
are roots of unity in distinct cosets modulo \(\mu_B\).

Here \(\mu_B\) denotes the group of \(B\)-th roots of unity.
We use the prime-by-prime decomposition of cyclotomic integers
developed by Cassels \cite{Cassels} and used in \cite{CMS}. Write \(M(b)\) for the
mean of \(|\sigma(b)|^2\) over all embeddings \(\sigma\). For a nonzero
algebraic integer the geometric mean is at least one by integrality
of the norm, so \(M(b)\ge1\).
Subtract the nearest integer to the mean of \(I\), leaving mean square
at most \(D\). Take a common cyclotomic modulus divisible by \(2B\)
and remove each prime power \(p^v\) with \(p>P\) successively.
At each step we keep every nonzero coefficient \(b\) within
the bound \(M(b)\le D\). To split such a coefficient, let \(L\)
be the cyclotomic field of the remaining modulus with \(p^v\) removed.
For \(\xi\) primitive of order \(p^v\) and \(Q=p^{v-1}\), write
\[
 b=\sum_{j=0}^{Q-1}\xi^j b_j,\qquad b_j\in\mathcal O_{L(\zeta_p)},
 \qquad \zeta_p=\xi^Q .
\]
This is unique by the relative degree, and integral by grouping
powers in the cyclotomic integer ring. Orthogonality over the lifts
of each unit modulo \(p\) gives \(\sum_j M(b_j)=M(b)\).

For each nonzero \(b_j\), expand it as
\(\sum_{i\bmod p} c_i\zeta_p^i\) over \(\mathcal O_L\). Only
translation of the entire coefficient array by a constant is ambiguous.
Averaging over primitive powers gives
\[
 (p-1)M(b_j)=\sum_{i<h}M(c_i-c_h).
\]
If the largest class of equal coefficients has size \(p-r\), there
are at least \(pr/2\) unequal pairs by summing the squares of class
sizes. Thus \(r\le2D<p/2\). Subtract the unique majority value so
exactly \(r\) entries remain nonzero. Counting just the pairs with a
zero entry now gives
\[
 \sum_i M(c_i)\le\frac{p-1}{p-r}M(b_j)
 \le M(b_j)+(r-1)/2 .
\]

Indeed \(D/(p-r)<1/2\). Each nonzero child thus has mean square at most
the parent's, as the other \(r-1\) children each cost at least one.
Equivalently the sum of \(M(c)-1/2\) over nonzero coefficients
never increases.
At small primes retain the first power and perform only the orthogonal
split into the \(b_j\)'s. Each surviving term costs at least one half,
whereas the initial cost is at most \(D-1/2\). Thus there are
at most \(2D-1\) terms. The exponents at each split distinguish
the resulting cosets. Restore the integer constant.

\paragraph{The orbit test.}
Work in a common cyclotomic field and take as base field
\(\mathbb Q(\zeta_B)\) or \(\mathbb Q(\zeta_{2B})\). Let \(G\) be
the group fixing the base field and \(b\) the size of the orbit
of \(I\) under \(G\). A root of unity \(\xi\) gives a column
\((\sigma(\xi))_{\sigma\in G}\) of norm one for the normalized
inner product. Merge columns whose ratio lies in the base field
by absorbing that ratio into the coefficient. Distinct remaining
columns have inner products of modulus at most \(1/P\).
Indeed, averaging a nontrivial higher digit at a small prime gives
zero. A nontrivial large prime contributes at most \(1/(p-1)\)
by the primitive root sum.

Suppose a polynomial in the conjugates has values of modulus at
most one except at \(I\), where its value is \(Y>1\). Suppose
also that the vector of these values on \(G\) is a linear combination
of at most \(N\) columns. Then
\[
 \boxed{\qquad \frac1b\ge \frac{1-(N-1)/P}{N}-\frac1{Y^2}.\qquad}
 \tag{2}
\]
Indeed the exceptional value occurs on a fraction \(1/b\) of \(G\).
If \(c\) is the vector of coefficients, Cauchy--Schwarz at the
identity gives \(Y^2\le N\|c\|^2\). On the other hand the squared
norm of the column combination is at most \(Y^2/b+1\). Its Gram
matrix has diagonal one and off-diagonal entries bounded by \(1/P\),
so this norm squared is at least \((1-(N-1)/P)\|c\|^2\).
This proves (2) when the factor is positive. Otherwise (2) is automatic.

\subsection{Large indices and the leading constant}
\paragraph{A linear test.}
Suppose \(I\ge60\), \(E>40000I^2\) and \(0<W\le 2+1.0001\sqrt I\).
Centering at \(W/2\) gives
\[
 D\le W^2/4+I^2/E+1/4<0.41I,\qquad X:=2I/W-1>\sqrt{2I}.
\]
For both inequalities it suffices to check \(I=60\) with the largest
allowed \(W\), since \(W/\sqrt I\) for this choice decreases.
Use the base field \(\mathbb Q(\zeta_B)\) and the linear polynomial
\(2x/W-1\). It maps the ordinary interval to \([-1,1]\), takes the
value \(X\) at \(I\), and uses at most \(N=l+1\le2D\) columns.
Since \(P\ge4D\), we have \(N\le P/2\). Thus (2) gives
\[
 \frac1b\ge\frac1{2N}-\frac1{X^2}>
 \frac1{1.64I}-\frac1{2I}>\frac1{10I}.
\]
Consequently \(E\le b\varphi(B)\le10I B\).

\paragraph{The uniform bound for \(I\ge60\).}
Take \(P=\lceil1.64 I\rceil\). The elementary estimate \(B\le4^P\)
follows by induction, using \(\binom{2k+1}{k}\le4^k\) to bound
the product of the primes in \((k+1,2k+1]\). Thus
\[
 E\le\max\{40000I^2,10I\,4^{1+1.64I}\}\le e^{3I}.
\]
Here the first term covers the case in which we did not need the
linear test. For the last inequality use \(40I<e^{I/2}\) and
\(\log4<1.4\). Now \(\log(32E(I-1))\le4I\), so (1) implies
\[
 n\le e^{3I}(1+9216I^4)< e^{6I},
\]
a contradiction.

\paragraph{The asymptotic bound.}
For part~(ii) we may suppose \(n\ge e^I\). For \(I\ge10^8\)
the same spectral calculation allows \(W=3+\sqrt I\), since
\(28u/s\le 1/(1+\sqrt I)\) and \(e^x\le1/(1-x)\) for \(0\le x<1\).
In the case \(E>40000I^2\) we now have
\[
 4D\le(3+\sqrt I)^2+4/40000+1\le I+7\sqrt I.
\]
Thus the linear test works with \(P=\lceil I+7\sqrt I\rceil\).
In either case \(E\le40000I^2 B\). Since
\(P\le\lceil1.64 I\rceil\), the same estimate as in the uniform
bound gives \(E\le e^{3I}\).
Substituting in (1) gives \(n\le I^8 B\). This is where the leading
constant comes from. By the prime number theorem,
\[
 \frac{\log n}{I}\le\frac{8\log I}{I}
     +\frac{P}{I}\,\frac{\sum_{p\le P}\log p}{P},
\]
and the right hand side tends to one.

\subsection{The uniform bound on the remaining interval}
It remains to prove part~(i) for \(21/4\le I\le60\).
Return to the assumption \(n\ge e^{6I}\) and the width
\(W=2+1.0001\sqrt I\). In this range (1) forces \(E>40000I^2\).
Indeed, substitute \(40000I^2\) for \(E\) in its right hand side.
The result is less than \(e^{6I}\) at \(21/4\) and its logarithmic
derivative is less than \(6\) thereafter.

For small \(I\), the linear test can give too little separation
between \(X\) and \(1\). A quadratic or cubic test increases the
exceptional value, at the cost of more columns. To keep that cost
down we count inverse pairs and use the discriminant to bound
their number.

\paragraph{Counting pairs.}
Start over \(\mathbb Q(\zeta_B)\).
If there are \(l\) nonconstant columns, then
\[
              l(1-(l-1)/P-l/P^2)\le V.                         \tag{3}
\]
To see this, fix an embedding \(\tau\) of \(\mathbb Q(\zeta_B)\)
and average over its extensions. The conditional variance is the
squared norm of \(\sum_i\tau(c_i)(\sigma(\xi_i))_{\sigma\mid\tau}\)
after projecting off the constant column. Before projection the Gram
matrix is bounded below by \(1-(l-1)/P\). Projection subtracts a
rank-one matrix of norm at most \(l/P^2\), since each column mean
has modulus at most \(1/P\). Thus the conditional variance is at least
\[
 \bigl(1-(l-1)/P-l/P^2\bigr)\sum_{i=1}^l|\tau(c_i)|^2.
\]
Average over \(\tau\). The left side is at most the total variance
\(V\), and each nonzero integral coefficient has mean square at least
one. This proves (3).

Since \(I\) is real, conjugating the expansion gives another
expansion of \(I\), now supported on the inverse cosets. The union
of the two supports, including the constant column, has size at
most \(2l+1\le P\). Thus its Gram matrix is positive definite on
each fiber. The coefficients over the base field are unique, so
the nonconstant cosets are closed under inversion.

A coset equal to its own inverse has a representative \(\xi\) with
\(\xi^2\in\mu_B\), hence \(\xi\in\mu_{2B}\). Enlarge the base to
\(\mathbb Q(\zeta_{2B})\) to absorb these terms into the constant.
From each of the other inverse pairs choose one representative.
This gives at most \(r=\lfloor l/2\rfloor\) variables, each used
with exponents \(1\) and \(-1\). Some columns may coalesce over the
larger field, which can only reduce the counts below.

Write \(b\) for the orbit size over this enlarged field.
Since \(I\) is real, adjoining \(\zeta_{2B}\) to \(\mathbb Q(I)\)
at least doubles the degree. Hence \(E\le b\varphi(2B)/2=b\varphi(B)\).
For \(t=1,2,3\) use the polynomial \(T_t(2x/W-1)\), with \(T_t\)
the Chebyshev polynomial of the first kind. Its exceptional value
is \(Y=T_t(X)\), where \(X=2I/W-1>1\). Each ordinary value has
modulus at most one. With at most \(r\) pairs the number of columns
is bounded by
\[
 N=1+2r\quad(t=1),\qquad N=1+2r+2r^2\quad(t=2).
\]
Indeed the quadratic adds \(2r\) squares and four products per pair
of distinct directions. We use the cubic only for one pair, when
the exponents run from \(-3\) to \(3\) and \(N=7\).

\paragraph{The discriminant bound.}
We claim that
\[
 V\le 0.001+\frac{W^2}{8}
           \left(1+\sqrt{\log(W/4)+0.001}\right).          \tag{4}
\]
Indeed write the \(m=E-1\) smaller conjugates as \(x_i=W(1+\cos\theta_i)/2\)
and \(c_j=m^{-1}\sum_i\cos(j\theta_i)\). Their ordered off-diagonal sum of
\(\log|x_i-x_k|\) is at least \(-2m\log I\) by the nonzero integral discriminant.
For \(z=1-10^{-6}\) use the kernel
\[
 K_{ik}=\log(W/4)-2\sum_{j\ge1}z^j\cos(j\theta_i)\cos(j\theta_k)/j .
\]
The two logarithms added to \(\log(W/4)\) are
\(\log|1-ze^{i(\theta_i\pm\theta_k)}|\).
Since \(|1-ze^{it}|^2\ge z|1-e^{it}|^2\), off the diagonal
\(K_{ik}\ge\log|x_i-x_k|+\log z\), and on it \(K_{ii}\ge2\log(1-z)\).
Average and keep the second Fourier term. As \(m>10^6\),
\[
 z^2 c_2^2\le\log(W/4)+[2\log I-2\log(1-z)]/m-\log z .
\]
This gives \(c_2^2\le\log(W/4)+0.001\). Center at \(W/2\) and use
\(\cos^2\theta=(1+\cos2\theta)/2\), allowing \(I^2/E\) for the exceptional point.

The following table completes the proof. In each row use the upper endpoint for (4) and \(I-1\) in (1), and the lower endpoint for the increasing \(X\) and for \(e^{6I}\).
The columns give the cutoff, maximum pair count from (3), polynomial degree, and upper bound on \(b\) from (2).

\begin{center}
\begin{tabular}{@{}lrrrr@{}}\toprule
Index interval & \(P\) & \(r\) & \(t\) & bound on \(b\)\\\midrule
5.25–5.7 & 16 & 1 & 3 & 14\\
5.7–5.85 & 18 & 1 & 2 & 11\\
5.85–6.2 & 22 & 1 & 2 & 9\\
6.2–6.4 & 28 & 1 & 2 & 8\\
6.4–6.75 & 22 & 2 & 2 & 263\\
6.75–8 & 18 & 2 & 2 & 517\\
8–9.5 & 28 & 2 & 2 & 30\\
9.5–12 & 28 & 3 & 2 & 1640\\
12–16 & 40 & 4 & 1 & 506\\
16–20 & 40 & 6 & 1 & 1716\\
20–30 & 58 & 8 & 1 & 188\\
30–40 & 66 & 13 & 1 & 460\\
40–60 & 96 & 18 & 1 & 295\\
\bottomrule
\end{tabular}
\end{center}
In each case (1) with \(E\le b\varphi(B)\) contradicts \(n\ge e^{6I}\).

For example, in the first row (3) excludes \(l\ge4\), leaving
at most one pair. The cubic test uses seven columns. With \(P=16\)
and \(X\) evaluated at \(I=5.25\), (2) gives \(1/b\ge1/14\).
Hence \(E\le14\varphi(B)=14\cdot5760\), which is already below
\(40000(5.25)^2\).

In Lean it suffices to test the first forbidden value \(l=2r+2\). Indeed the left side of (3) increases for \(2l\le P\),
and \(l\le2D-1<P/2\). The accompanying \texttt{check\_bounds.py} verifies
the table using rational arithmetic. It excludes each integer
\(2r+2\le l\le2D-1\) by (3), substitutes in (2), then uses the exact
product \(\varphi(B)=\prod_{p\le P}(p-1)\) in (1).
\end{proof}

\appendix
\section{The Lean formalization}\label{lean}

\subsection{What the proofs establish}
The Lean proofs are implications. Write \(C\) for the construction of
the standard invariant and \(S\) for the consequence of the small-index
classification stated below. Neither result has yet been formalized.
The two declarations in \texttt{Solution.lean} prove
\[
 \begin{aligned}
 C &\Longrightarrow \bigl(S\Longrightarrow\text{Theorem~\ref{index}(i)}\bigr),\\
 C &\Longrightarrow \text{Theorem~\ref{index}(ii)}.
 \end{aligned}
\]
Part~(i) uses the classification to treat \(4<I\le21/4\).
In part~(ii) we may choose the threshold above \(21/4\).
It depends only on \(\varepsilon\), since Lean chooses it before
the inclusion, the tower and \(s\).

Both \(C\) and \(S\) are propositions about all finite-index
inclusions of \(\mathrm{II}_1\) factors. They are explicit arguments
to the proofs that use them. The two placeholders in
\texttt{Challenge.lean} mark the statements to be checked.
The comparator checks that the independently compiled proofs in
\texttt{Solution.lean} have these statements, including their
hypotheses, and checks their axiom dependencies.
The library audit \texttt{AuditAll.lean} allows only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
We omit the common namespace \texttt{SpectralBounds} below.

\subsection{From an inclusion to the two hypotheses}
A factor is represented as an infinite-dimensional von Neumann
factor with a faithful normal tracial state. The inclusion comes with
its trace-preserving expectation and a finite right Pimsner--Popa
frame \((u_i)\). The index is \(\sum_i\tau(u_i^*u_i)\).
Lean checks independence of the frame.

We number the levels of a Jones tower by \(M_0=N\), \(M_1=M\).
Each step is a basic construction, and a trace-preserving
isomorphism identifies the first two levels with the given inclusion.
In \texttt{JonesTower.First}, \(s+1\) is the first level at which
the positive box dimension \(\dim(N'\cap M_j)\) differs from the
\(j\)th Catalan number. This numerical convention agrees with the
definition in the introduction for \(I>4\). Temperley--Lieb embeds
faithfully in each shading, and one-click rotation identifies the
two box spaces. Lean proves equality of the two categorical word
dimensions. The identification of both concrete shadings with the
planar algebra is part of the usual interpretation of the standard
invariant and is not proved separately here.
The two principal graphs come from the towers of relative commutants
\(M_i'\cap M_{i+j}\) for \(i=0,1\). Vertices are new simple blocks,
identified at levels \(j\ge2\) by the vanishing of the last Jones
projection. Edge multiplicities are dimensions of corners cut out
by minimal projections at successive levels. Finite depth means
that both graphs are finite.

The two hypotheses have the following content in
\texttt{SubfactorTheorems.lean}.
\begin{enumerate}
\item \(S\) is \texttt{SmallIndexClassification}
\cite[Theorem~A and \S3.1, after Question~2]{AMP}. If \(4<I\le21/4\) and the first discrepancy
occurs at \(s+1\), then \(s\le7\). Thus \(s\ge8\) implies
\(I>21/4\) in our range. This makes no assertion when there is
no discrepancy.
\item \(C\) is \texttt{StandardInvariantConstruction}. It gives existence of a
Jones tower and identifies the standard invariant in each such tower.
See Jones \cite{Jones} and Pimsner--Popa \cite{PP} for the basic
construction and its iteration, and \cite{MS} for the bimodule
description.
The reciprocal trace of the first Jones projection is the frame
index, and all the relative commutants are finite-dimensional.
In either graph the first box dimension counts two-step returns to
the root, the sum of the squares of the incident multiplicities.
For \(I>4\) and first box dimension one, the basic bimodule and
its conjugate generate a shaded category as described below.
Its strand dimension is \(\sqrt I\), its word endomorphism dimensions
are the given box dimensions, and its two rooted graphs agree
with the given graphs, including multiplicities.
\end{enumerate}
Lean handles a first box of dimension greater than one directly,
with \(s=0\). In the irreducible case the same shaded category
gives both the spectral model and the even part used for indicators.

\subsection{Where to find each result}
The comparator targets exactly the first two rows of the table.
The other results are proved in the accompanying library.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Paper & Lean declaration \\
\midrule
Theorem~\ref{index}(i) & \texttt{Palomar.index\_bound}\\
Theorem~\ref{index}(ii) & \texttt{Palomar.asymptotic\_index\_bound}\\
Existence and uniqueness of \(s\) & \texttt{TowerOf.exists\_first}\\
Path attachment example & \texttt{TowerOf.attached\_path\_bound}\\
Theorem~\ref{spectral}, spectral comparison & \texttt{TowerOf.spectral\_comparison}\\
Theorem~\ref{spectral}, infinite-depth norm & \texttt{TowerOf.spectral\_norm}\\
Lemma~\ref{positive} & \texttt{Spectral.Model.class\_state}\\
Proposition~\ref{degree} & \texttt{TowerOf.degree}\\
\bottomrule
\end{tabular}
\end{center}

Both comparator statements take as input a tower and a natural
number \(s\) satisfying \texttt{JonesTower.First}. The separate
existence and uniqueness proof in \texttt{InclusionBounds.lean}
shows, using \(C\), that every finite-depth tower of index greater
than four has exactly one such \(s\). Indeed, if \(A\) is adjacency,
\(e\) the root vector and \(d\) the dimension vector normalized at
the root, then
\[
 I^j=\langle A^j e,d\rangle^2
 \le \|A^je\|^2\|d\|^2=b_j\|d\|^2.
\]
Here \(b_j\) counts closed walks of length \(2j\) from the root.
At finite depth \(\|d\|^2\) is finite, so eventually \(b_j>4^j\),
whereas the \(j\)th Catalan number is at most \(4^j\).

The same file proves
Proposition~\ref{degree} using \(C\) alone.
The path bound and both conclusions of Theorem~\ref{spectral}
in \texttt{InclusionSpectrum.lean} use \(C\) and \(S\).
Lemma~\ref{positive} is proved directly for the spectral model in
\texttt{ClassState.lean}. Lean proves positivity on complex
linear combinations of simple classes, unit mass and the existence
of one probability measure representing all the moments.

\subsection{From the standard invariant to the spectrum}
For \(I>4\) and \(s\ge1\), hypothesis \(C\) supplies a generated shaded category. We describe
what this includes and how Lean obtains the inputs to
\texttt{Spectral.Model.comparison}.

\paragraph{Shading and dimensions.}
In \texttt{Triangle.Cups} the category is complex linear, rigid,
pivotal and semisimple, with finite-dimensional morphism spaces.
Each object has a finite decomposition, even when there are
infinitely many simple classes. The strand \(T\) is self-dual.
In \texttt{ShadedTower} the unit splits into two simple roots
\(e,e'\) of dimension one. The strand changes sides, and
\(\dim(eT)=\delta\).
To see why one scalar suffices, let \(p,p'\) project onto the
two simple units \(e,e'\). Closing \(eT\) on the right gives
\(p\dim_R T\), while closing \(Te'\) on the left gives
\((\dim_L T)p'\). These closures have the same scalar trace since
\(eT=Te'\). Self-duality gives \(\dim_R T=\dim_L T\), and each
projection has scalar trace one. Thus both coefficients of
\(\dim_R T\) are \(\delta\). The two projections determine the source and target of
each simple. Tensoring by \(T\) gives the graph and self-duality
gives edge reversal. Closing the strand gives the dimension
equation \(\sum_{e:x\to y}d_y=\delta d_x\). The cup exhibits
a simple unit in \(x\bar x\), giving \(d_x^2\ge1\).
The kernel construction, the ballot recurrence and the return
at \(s+2\) are proved in Lean from these data and the first
discrepancy of the positive box dimensions.

\paragraph{Positivity.}
The category has a monoidal dagger compatible with its linear
structure. The adjoint of evaluation is the opposite pivotal cup.
The scalar trace agrees on left and right closures and takes the
identity on each simple to its positive dimension. For nonzero
\(f\) out of a simple, the scalar of \(f^*f\) has positive real
part. From these properties Lean constructs orthonormal bases
and proves the weighted trace formula. In the proof of (P), it
realizes the trace inner product by multiplying the matrix entries
in each simple block \(z\) by \(\sqrt{d_z}\). It proves that
bending preserves this inner product and that closing the three
comparison maps gives the required pairing. Generation ensures
that these calculations on word summands apply to all simples.

\paragraph{The measure in Lemma~\ref{positive}.}
Lean compresses multiplication by \(T\) to the span of the first
\(N+1\) powers, starting with the unit. Its first \(N\) iterates on
the unit are unchanged. Diagonalizing the compression gives a
probability measure on \([-\delta,\delta]\) with the correct moments
through degree \(N\). This suffices for the polynomial argument at
\(N=n+1\). To represent all moments simultaneously, take a limit
of the integrals along a nonprincipal ultrafilter in \(N\). This
gives a positive functional of mass one on continuous functions.
Its Riesz representing measure has all the required moments.

\paragraph{Transport to the principal graphs.}
The regular representation contains both rooted graphs.
The rooted graph identifications in \(C\) induce unitaries on
\(\ell^2\). In \texttt{SubfactorSpectrum.lean} Lean transports
the adjacency operators and their spectral bounds along these
unitaries. The estimate before using the classification is
\texttt{Spectral.Model.free}. Hypothesis \(S\) supplies the
index bound that gives \(q\ge1.7\) for the final estimate.

The endpoint argument also works in the regular representation,
where one must rule out finite components. Indeed, suppose
a finite nonempty set \(S\) is closed under taking neighbors. Let \(D\)
consist of all simple summands of \(\bar x y\) for \(x,y\in S\).
Associativity shows that \(D\) is also closed under taking neighbors.
Since \(S\) contains an edge, it contains vertices ending on both
sides. Each \(\bar x x\) contains the unit on the side where \(x\)
ends, so \(D\) contains both units. It would therefore contain every
simple summand of every power of \(T\). More generally, for any simple
\(v\), the summands of \(v z\) for \(z\in D\) form a finite set closed
under neighbors and containing \(v\). Thus even one infinite component
precludes such an \(S\).

\subsection{From the standard invariant to the indicators}
At finite depth the category generated by \(T\) has finitely many
simple classes. The following steps give the categorical input to
Proposition~\ref{degree}.
\begin{enumerate}
\item Lean constructs the positive even part as the full subcategory
on objects supported by the positive root projection on both sides.
This condition passes to subobjects and quotients by naturality.
The tensor product is inherited, with the positive root as unit.
The ambient coevaluation is restricted to this summand and the
evaluation is projected onto it. Lean checks the zigzags, the
pivotal structure and the trace comparison. The dimensions of
simples in the corner are positive, so the dimension character
agrees with Frobenius--Perron dimension.

The two-strand splitting gives a simple \(X\) of dimension \(I-1\).
Every ambient strand power splits into the two rooted words.
A simple in the positive corner can occur only in the positive
word and only at even length. Hence it occurs in some power
of \(1\oplus X\), and therefore in some power of \(X\).
This gives the generator and its normalization in
\texttt{EvenGenerator.lean}. The number of paths of length \(j\)
from \(y\) to the unit is the multiplicity of \(y^\vee\) in \(X^j\)
by tensor adjunction. This gives the connectivity needed for
the maximum principle in the field argument.
\item In \texttt{IndicatorIdentityFormula.lean} Lean proves the categorical
trace identity of \cite{NS} for every \(j\ge1\),
\[
 \operatorname{Tr}(\theta_{\mathcal I X}^j)
   = \operatorname{FPdim}(\mathcal C)\,\nu_j(X)\,1_{\mathbf1}.
\]
Here \(\mathcal I X\), the central twist, the trace and the indicator are
Tau Ceti constructions. The two induction adjunctions reduce
the trace calculation to the unit summand. Sliding a cap and cup
past the inverse twist and iterating gives the trace of inverse
pivotal rotation. Both operators have finite order, so complex
conjugation gives the formula with positive powers. Lean obtains the finite semisimple center
and proves that taking the trace of a natural endomorphism gives an
additive invariant. Expanding this invariant on the simple classes
of the center and applying adjunction gives the weighted moment
formula. Lean proves the field assertion for the weights and
computes their sum by induction.
Lean also proves finite order of the twists, as explained below.
At a common exponent \(m\) this sum is the trace of pivotal
rotation. Lean uses the order of rotation to prove
\(I\in\mathbb Q(\zeta_m)\) in \texttt{IndicatorField}.
\item To construct a symmetric self-duality in
\texttt{StrandSymmetry.lean}, start with any isomorphism
\(f:T\to T^\vee\). If \(p\) projects onto the summand with positive
source, use \(fp+(fp)^t\), where \(t\) denotes pivotal transpose.
Transposition exchanges source and target, which have opposite
shades. Thus the map restricts to \(f\) on one summand and \(f^t\)
on the other, so it is invertible. Involutivity of transpose makes
it symmetric. This pairing defines a monoidal interpretation of
Temperley--Lieb diagrams.
It respects pivotal rotation on the strand pair. Projecting to
the positive summand of the tensor unit commutes with this
rotation. If a linear combination of disk diagrams maps to zero,
its closure against every disk diagram vanishes. Bending to a square
box and using nondegeneracy of the Markov trace gives injectivity.
The dimensions agree by the initial Catalan ranks. Thus the
matchings form a basis and rotation advances the boundary points
by two places. Lean counts the fixed matchings and proves additivity
of indicators by sliding projections. Subtracting the contribution
of the unit gives the indicators of \(X\), including the exceptional
value at \(j=1\).
\end{enumerate}

Lean derives integrality, the spectral restriction on conjugates,
the degree estimates and the numerical bounds, including all thirteen
rows of the table. The Python checks are independent of the Lean proof.
For \(s<29\), the weaker formulation \texttt{Arithmetic.FiniteDepth}
requires no graph or center data. Its uniform and asymptotic theorems
cover this range even when \(f_2\) need not be simple.

\subsection{Finite order of the twists}
We give the argument used in \texttt{TwistOrder}, following the
determinant method of Etingof \cite{Etingof}. Work in any braided fusion category with a
balanced structure. Write \(d_X=\operatorname{FPdim}X\) and
\(D=\sum_i d_i^2\), with \(i\) ranging over simples.
For any group homomorphism \(\ell:\mathbb C^\times\to(\mathbb R,+)\)
and automorphism \(p\) of \(X\), put
\[
 L(p)=\sum_i d_i\,\ell\bigl(\det(p_*:\operatorname{Hom}(i,X)
       \to\operatorname{Hom}(i,X))\bigr).
\]
This is additive under composition and invariant under conjugacy.
For any additive invariant \(a\) of objects,
\(\sum_i d_i a(iY)=d_Y\sum_i d_i a(i)\) by reciprocity.
Apply this to the log determinant above as a function of its source.
Moving a tensor factor across the Hom space gives
\(L(p\otimes1_Y)=d_Y L(p)\), and braiding gives the other order.

Write \(t(X)=L(\theta_X)\) and let \(b(X,Y)\) be \(L\) of the double
braiding. Naturality makes the twist act by \(\theta_i\) on
\(\operatorname{Hom}(i,X)\), so \(t\) is additive on direct sums.
Balancing and the two hexagons respectively give
\[
 t(XY)=d_Yt(X)+d_Xt(Y)+b(X,Y),\qquad
 b(X,YZ)=d_Y b(X,Z)+d_Z b(X,Y).
\]
Indeed the double braiding with \(YZ\) factors into conjugates of
the two double braidings with the unused strand left straight.
Weighting the first identity by \(d_X\) and summing over simple
\(X\) gives \(\sum_i d_i b(i,Y)=-D t(Y)\).
Doing the same to the second gives \(t(YZ)=d_Yt(Z)+d_Zt(Y)\).
Thus \(b=0\), hence \(t=0\). In particular \(d_i\ell(\theta_i)=0\)
for every simple \(i\). An element of infinite order admits a
homomorphism taking it to one, by extending from its cyclic subgroup
using divisibility of \(\mathbb R\). Thus every twist scalar has
finite order.

\end{document}